\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*}
\numberwithin{equation}{subsection}
\renewcommand{\theequation}{\ifnum\value{subsection}=0 \thesection\else\thesubsection\fi.\arabic{equation}}
\newtheorem{theorem}[equation]{Theorem}
\newtheorem{proposition}[equation]{Proposition}
\newtheorem{lemma}[equation]{Lemma}

\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}

\theoremstyle{remark}

\DeclareMathOperator{\ed}{ed}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\Spf}{Spf}
\DeclareMathOperator{\Spa}{Spa}
\DeclareMathOperator{\Hom}{Hom}

\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\Fil}{Fil}
\DeclareMathOperator{\gr}{gr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\GL}{GL}

\newcommand{\et}{\mathrm{\acute et}}
\newcommand{\proet}{\mathrm{pro\acute et}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\HT}{\mathrm{HT}}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Qp}{\mathbb Q_p}
\newcommand{\Ohat}{\widehat{\mathcal O}}
\newcommand{\cO}{\mathcal O}
\newcommand{\cH}{\mathscr H}
\newcommand{\TT}{\mathbb T}
\newcommand{\HH}{\mathbb H}
\newcommand{\fB}{\mathfrak B}
\newcommand{\fX}{\mathfrak X}
\newcommand{\bB}{\mathcal B}
\newcommand{\bX}{\mathcal X}
\newcommand{\eps}{\varepsilon}
\newcommand{\Sen}{\mathsf S}
\title{Essential dimension of geometric local systems}
\author{Mark Kisin\thanks{Supported in part by NSF grant DMS-2502326.}\\
\small Department of Mathematics, Harvard University}

\begin{document}
\maketitle

\begin{abstract}
Let $f:X\to B$ be a smooth projective family over a smooth complex
variety, and let $\HH=(R^m f_*\mathbb Z)/\mathrm{tors}$. We prove that
there is an integer $N$ such that, whenever $p^n\geq N$, the essential
dimension at $p$ of $\HH/p^n$ is at least the dimension of its period
image. This proves the Brosnan--Fakhruddin conjecture for these local
systems. The proof compares the geometric Sen operator with the Higgs
field. Integral Hodge--Tate theory gives a bound uniform in large
primes. For each remaining prime, a bounded rational comparison at
one geometric point suffices when $n$ is large.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:introduction}

Let $B$ be a smooth irreducible complex algebraic variety, and let
$\HH$ be an integral variation of Hodge structure on $B$. For a
positive integer $N$, the finite local system $\HH/N = \HH\otimes \mathbb Z/N \mathbb Z$ determines
a finite \'etale cover of $B$. Its essential dimension at a prime
$p$ is the least dimension of a variety from which this cover can
be obtained by rational pullback, after a generically finite base
change of degree prime to $p$. We recall the field-theoretic
definition in \S\ref{sec:compression}.

Motivated by the results for Shimura varieties in \cite{FKW21},
Brosnan and Fakhruddin conjectured that, for a polarized integral
variation with period map $\Phi$, there is an integer $N_0$ such that
\begin{equation}\label{eq:BF}
 \ed_p(\HH/p^n)\geq\dim\Phi(B)
 \qquad\text{if }p^n\geq N_0
\end{equation}
\cite[\S1.5, Conjecture 1]{BF}. We prove this assertion when $\HH$
is the full cohomology of a smooth projective family, modulo torsion.

\begin{mainthm}\label{thm:main}
Let $f:X\to B$ be a smooth projective morphism, with $B$ a smooth
irreducible complex variety, and fix $m\geq0$. Put
$\HH=(R^m f_*\mathbb Z)/\mathrm{tors}$, and let $d$ be the dimension
of its period image. There is an integer $N\geq2$ such that, for
every prime $p$ and every integer $n\geq1$ with $p^n\geq N$,
\[
 \ed_p(\HH/p^n)\geq d.
\]
\end{mainthm}

We first prove the inequality for $\HH/p$ at sufficiently large primes. 
We then treat the finitely many remaining primes, allowing the required exponent
to depend on $p.$ We do not know how to extend the result to an arbitrary variation of 
Hodge structure and this remains an interesting question. 

\subsection{A sketch of the proof}
For simplicity we sketch only the argument for $p$ sufficiently large. 
The argument for the remaining primes is given in \S\ref{sec:fixed-prime}. 
It is in fact somewhat easier, since the result is only required to hold with $n$ sufficiently large. 
A standard argument reduces us to a statement for a proper smooth family 
over a finite extension of $\Qp,$ however it will be useful to give a precise formulation. 
Let $K$ be a finite extension of $\Qp$, with ring of integers $\cO_K$ and residue
field $k$. Set $C=\widehat{\overline K}$. Let
$f:\bX\to\bB$ be smooth projective, where $\bB$ is smooth over $\cO_K$
and its generic and special fibres are geometrically integral.
Assume that the Hodge cohomology sheaves
$R^a f_*\Omega^b_{\bX/\bB}$ are locally free and commute with base
change. Assume also that the relative de Rham cohomology and its
Hodge filtration are locally free and commute with base change,
and that $\TT=R^m f_{K,\et*}\Zp$ is finite free.

Write
\[
 E^i=R^{m-i}f_*\Omega^i_{\bX/\bB},\qquad
 \theta_i:E^i\longrightarrow E^{i-1}\otimes\Omega^1_{\bB/\cO_K}
\]
for the Hodge bundles and their Higgs field, induced by the
Gauss--Manin connection. We set $E^i=0$ outside $0\leq i\leq m$.
The rank of the Higgs field means the
rank of the contraction map
\begin{equation}\label{eq:contraction}
 \theta: T_{\bB/\cO_K}\longrightarrow\bigoplus_i\Hom(E^i,E^{i-1}),
 \qquad D\longmapsto(\theta_i(D))_i.
\end{equation}
Let $d_0$ be its generic rank on the special fibre.

\begin{mainthm}\label{thm:good-model}
Under these hypotheses,
\[
 \ed_{C,p}(\TT/p|_{\bB_C})\geq d_0
 \qquad\text{if }p>m+3.
\]
\end{mainthm}

To prove Theorem \ref{thm:good-model}, let  $\mathfrak D=\Spf\cO_{C}\langle z\rangle.$ 
We again write $f:X \rightarrow B$ for the generic fiber of $f,$ and we denote by $\widehat \bX \rightarrow \widehat{\bB}$ 
the $p$-adic completion of $f.$ Suppose that 
$s: B \rightarrow Z$ is a rational map over $C$ such that $\dim Z < d_0,$ and $\TT/p$ descends to $Z.$ 
(We ignore here the auxiliary prime to $p$ covering, which is straightforward to deal with.) 
The idea is to construct a map of formal schemes $\gamma:\mathfrak D\to\widehat{\bB}$ 
such that $s\circ\gamma|_C$ is well defined and constant. Then $\gamma^*(\TT/p)$ is constant, and 
the theory of the geometric Sen operator gives a contradiction, provided the pullback of the Kodaira--Spencer 
map $\theta$ is non-zero modulo $p^{\eps''}$ at the origin, where $\eps'\in\mathbb Q$ satisfies 
$$ \eps: =1/(p-1) < \eps' < 1 - (m+1)\eps = \eps''.$$
We normalize $v(p)=1$ and fix a scalar $p^{\eps'}\in C$ of valuation $\eps'$.
To construct $\gamma$ we choose a suitable point $x \in \widehat \bB(\mathcal O_C)$ and a derivation $D$ of 
$\mathcal O_{\bB}$  
(defined on an open containing $x$) such that $D(\mathcal O_Z) = 0,$ and $x^*(\theta(D))$ is non-zero modulo 
the maximal ideal of $\mathcal O_C,$ and define $\gamma$ by 
$$ \gamma^*(a) = \sum_{j=0}^\infty \frac {p^{\eps'j}}{j!} x^*D^j(a)z^j.$$
Crucially, the existence of $\gamma$ satisfying these properties does not depend on the integral properties of the map $s.$ 
Such a dependence would be fatal, as $s$ depends on $p.$ 

Let us explain the use of the geometric Sen operator in more detail.
Write $\mathbb D$ for the generic fiber of $\mathfrak D.$ 
For a finite free $\Zp$-local system $\mathbb L$
on $\mathbb D$, put $V^+=\mathbb L\otimes\Ohat_{\mathbb D}^+$
and $V=V^+[1/p]$, where $\Ohat_{\mathbb D}^+$ is the completed
integral structure sheaf on the pro-\'etale site of $\mathbb D$.
Its geometric Sen operator is a map
$\Sen_{\mathbb L}:V\to V\otimes\Omega^1_{\mathbb D/C}(-1)$,
where $(-1)$ denotes the Tate twist. If $\mathbb L/p$ is
constant and $p>2,$ Proposition~\ref{prop:Sen-small} gives
\begin{equation}\label{eq:Sen-estimate-intro}
 \Sen_{\mathbb L}(V^+)\subset
 pV^+\otimes_{\cO_{C}}\cO_{C}\,dz(-1).
\end{equation}
Apply this to $\mathbb L=\gamma^*\TT$ so $\mathbb L/p$ is constant. 
Under the hypotheses of Theorem~\ref{thm:good-model}, we use Scholze's results 
\cite{Scholze} to control the comparison between the \'etale
and Hodge lattices in $V$, and Howe's theorem \cite{Howe} identifies the graded Sen operator 
with $\theta_\gamma = \gamma^*(\theta)\circ d\gamma$. These comparisons turn 
\eqref{eq:Sen-estimate-intro} into
\begin{equation}\label{eq:estimate-intro}
 v(p^{\eps'}\gamma^*(\theta(D))|_0) = v\bigl(\theta_\gamma(\partial_z)|_0\bigr)
 \geq 1-(m+1)\eps > \eps'
\end{equation}
(Proposition~\ref{prop:local-estimate}).
This is a contradiction as $v(\gamma^*(\theta(D))|_0) = 0.$

In fact, in the proof, it is more convenient to take $x$ to be the geometric point associated with the valuation at 
the generic point of the special fibre of $\bB.$ So $x$ is defined over a complete algebraically closed extension \(C'/C\). 
The disc $\mathfrak D$ is then defined over $\mathcal O_{C'}$, but the argument above remains unchanged. 

We remark that it should be possible to adapt the above proof, at least for 
sufficiently large $p,$ to other versions of integral $p$-adic Hodge theory, 
for example Faltings' integral crystalline theory \cite{Faltings99}, 
or the prismatic theory of Bhatt--Scholze \cite{BS}. As remarked above, 
the key observation is that the map $\gamma$ above can be chosen without 
any assumptions on the integral behaviour of the map $s$. We leave this as an exercise for the reader. 

\subsection{Relation to earlier work} In the paper  \cite{FKW21} 
with Farb and Wolfson, we used deformation theory at ordinary 
points to prove incompressibility of congruence covers. Fakhruddin and Saini extended 
the finite group scheme method to certain nonordinary cases in
\cite{FS}. At the time of writing \cite{FKW21}, it was already clear to us that, 
morally speaking, there should be an argument with the Kodaira--Spencer map, 
but we were unable to make this work without assuming good reduction properties 
of the map $s.$

The paper \cite{KisinShimura} proves $p$-incompressibility of principal congruence covers of
Shimura varieties at all sufficiently large good primes. For exceptional groups the results of 
the present paper do not contain those of \cite{KisinShimura}, as the corresponding 
variations of Hodge structures are not known to be motivic.

In \cite{FKW24}, Farb, Kisin, and Wolfson use prismatic
cohomology to obtain lower bounds for essential dimension from
differential forms. Here we compare the Hodge bundles with the
lattices induced by the local system on its Hodge--Tate graded
pieces. Proposition~\ref{prop:lattice} gives the required bound by
retaining the integral Kummer complexes in Scholze's relative
Hodge--Tate comparison \cite{Scholze}. We use the local integral
calculation and d\'ecalage estimates of Bhatt, Morrow, and Scholze
\cite{BMS}, in the relative form of Gaisin and Koshikawa \cite{GK}.
Geometric Sen theory \cite{RC} and Howe's theorem \cite{Howe} then relate
this comparison to the Higgs field. We apply these results
directly to the family over the formal disc.

The argument at a fixed prime uses only the rational comparison
and geometric Sen theory. It is given in \S\ref{sec:fixed-prime};
\S\ref{sec:spreading} combines the two arguments to prove
Theorem~\ref{thm:main}.

\section*{AI use} Extensive use of GPT Astra was made both to arrive at the proofs 
of the results presented here, and to write a first draft of the manuscript. Significant human 
effort was needed to check and refine the arguments, and make the paper more readable. 
Part of this work was done at {\em The Overhang}, held in San Francisco on 9--10 September 2026. 
We thank the organizers and other participants for a very pleasant experience. 
\section{\texorpdfstring{$p$}{p}-adic Hodge theory}

\subsection{Constancy and the geometric Sen operator}
\label{sec:small-Sen}

We first prove an integral estimate on a disc. 

Let $C$ be any complete algebraically
closed extension of $\Qp$. Write $\cO_C$ for its valuation
ring and $\mathfrak m_C$ for the maximal ideal, and normalize
$v(p)=1$. Fix compatible $p$-power roots of unity and set
\[
 \eps=\frac1{p-1}.
\]
For a rational number $a$, the notation $p^a M$ denotes the
multiple of an $\cO_C$-module $M$ by a scalar of valuation $a$;
it is independent of the scalar chosen. If $M$ is finite free, and $m \in M,$ 
we write $v(m)$ for the minimum of $v(\lambda(m))$ over linear maps 
$\lambda: M \rightarrow \cO_C$ (which is well defined).

An almost zero module is a module killed by $\mathfrak m_C$.
The almost category is the quotient by these modules; a
superscript $a$ denotes passage to this category. When working
there we suppress this superscript. 
If $M$ is finite free and $x\in M[1/p]$ satisfies $\mathfrak m_Cx\subset p^aM,$ then $v(x)\geq a.$

For a smooth rigid space $B/C$, write $B_{\proet}$ for its
pro-\'etale site and $\Ohat_B^+$ for the completed integral
structure sheaf. Put $\Ohat_B=\Ohat_B^+[1/p]$. For a finite
free $\Zp$-local system $\TT$ on $B$, put
\[
 V^+=\TT\otimes_{\Zp}\Ohat_B^+,\qquad V=V^+[1/p].
\]
The geometric Sen operator is the $\Ohat_B$-linear Higgs field
\begin{equation}\label{eq:Sen}
 \Sen_\TT:V\longrightarrow
 V\otimes_{\cO_B}\Omega^1_{B/C}(-1)
\end{equation}
of \cite{RC}. Here $(i)$ is the usual Tate twist.

Let $t$ be an indeterminate and set
\[
 A^+=\cO_C\langle t,t^{-1}\rangle,\quad
 A_\infty^+=\cO_C\langle t^{\pm1/p^\infty}\rangle,\quad
 A=A^+[1/p],\quad A_\infty=A_\infty^+[1/p].
\]
The second ring is the $p$-adic completion of the union of the
finite-level rings. The map
$Y=\Spa(A_\infty,A_\infty^+)\to\Spa(A,A^+)$ is an affinoid
perfectoid pro-\'etale cover with group $\Gamma=\mathbb Z_p(1)$.
Let $\sigma\in\Gamma$ be the generator satisfying
$\sigma(t^{1/p^j})=\zeta_{p^j}t^{1/p^j}$ for all $j$.

We also write $v$ for the Gauss valuation on $A_\infty$ and
for the minimum valuation of the entries of a matrix over $A_\infty$.

\begin{lemma}\label{lem:basis}
Let $\TT$ be a finite free $\Zp$-local system on $\Spa(A,A^+)$.
Suppose $\TT/p^n$ is constant. For every
rational $0\leq\beta<n$, the module $H^0(Y,V^+)$ has an
$A_\infty^+$-basis in which the matrix of $\sigma$ is congruent
to $1$ modulo $p^\beta$.
\end{lemma}
\begin{proof}[Reference]
Put $h=\rk\TT$. A choice of basis of the constant local
system $\TT/p^n$ gives an isomorphism of sheaves
\[
 V^+/p^n\simeq(\Ohat^+/p^n)^h.
\]
By \cite[Lemma 5.9]{Wang}, applied with $a=n$, the module
$M=H^0(Y,V^+)$ is finite free of rank $h$ and, for
$0<\beta<n$, the trivialization of $V^+/p^n$ induces a
$\Gamma$-equivariant isomorphism
\[
 M/p^\beta M\simeq(A_\infty^+/p^\beta)^h.
\]
and the matrix of $\sigma$ on $M/p^\beta M$ is $1$ mod $p^{\beta}$ in this basis. 
The proof in loc.\ cit. uses only almost
acyclicity on affinoid perfectoid objects and almost algebra,
so applies over the present field $C$.
\end{proof}

\begin{lemma}\label{lem:gauge}
Let $M$ be a finite free $A_\infty^+$-module of rank $h$ with
continuous semilinear $\Gamma$-action. If its matrix $P$ for $\sigma$
satisfies $v(P-1)\geq\beta>\eps$, an integral change of basis
makes $P$ a matrix $P_0\in1+p^\beta M_h(A^+)$.
\end{lemma}
\begin{proof}
Projection onto the monomials with integral exponents
gives a bounded $A$-linear decomposition
\begin{equation}\label{eq:characters}
 A_\infty=A\oplus N.
\end{equation}
The projection to $A$ has norm one. On a monomial $t^{u/p^s}$ with
$s\geq1$ and $p\nmid u$, the operator $\sigma-1$ acts by
multiplication by $\zeta_{p^s}^u-1$.
The operator $(\sigma-1)^{-1}$ on the $C$-linear span of these monomials is
bounded, so extends to its completion $N$.
Consequently
\begin{equation}\label{eq:inverse-bound}
 v\bigl((\sigma-1)^{-1}x\bigr)\geq v(x)-\eps
 \qquad(x\in N).
\end{equation}

Write $P=1+D+E$ using \eqref{eq:characters}, with $D$ and $E$ in 
$M_h(A)$ and $M_h(N)$ respectively. Suppose $v(E)\geq s\geq\beta$. Put
\[
 Q=-(\sigma-1)^{-1}E,\qquad B=1+Q,\qquad
 P'=B^{-1}P\sigma(B).
\]
By \eqref{eq:inverse-bound}, $v(Q)\geq s-\eps>0$; both $B$
and its inverse are integral. Using $\sigma(B)-B=-E$, we first
compute
\[
 B(P'-1)=(P-1)\sigma(B)-E=D+(D+E)\sigma(Q).
\]
Subtracting $BD=D+QD$ gives
\[
 B(P'-1-D)=(D+E)\sigma(Q)-QD.
\]
Both terms on the right have valuation at least
$s+\beta-\eps$. Multiplying by the integral matrix $B^{-1}$
gives the same bound for $P'-1-D$.
Now replace $P$ by $P'$ and repeat the above. Each iteration increases 
$v(P-1-D)$ by at least $\beta-\eps.$ The products of the changes of
basis converge in $\GL_h(A_\infty^+),$ and taking the limit of the matrices $P$ 
gives the required $P_0$.
\end{proof}

\begin{proposition}\label{prop:Sen-small}
Let $\TT$ be a finite free $\Zp$-local system on the generic
fibre $\mathbb D$ of $\mathfrak D=\Spf\cO_C\langle z\rangle$.
If $\TT/p^n$ is constant and $n>\eps$, then
\[
 \Sen_\TT(V^+)\subset
 p^nV^+\otimes_{\cO_C}\cO_C\,dz(-1)
\]
as an inclusion of sheaves on $\mathbb D_{\proet}$.
\end{proposition}
\begin{proof}
The formal opens where $z$, respectively $1+z$, is invertible
cover $\mathfrak D$. Each is isomorphic to $\Spf A^+$, with
$t=z$, respectively $t=1+z$. On these opens $d\log t$ is a
unit multiple of $dz$, so it suffices to prove the estimate
on $\Spa(A,A^+)$.

Fix a rational $\beta$ with $\eps<\beta<n$.
Lemmas~\ref{lem:basis} and~\ref{lem:gauge} give an integral
basis of $M=H^0(Y,V^+)$ whose $A$-span $M_0$ is
$\Gamma$-stable and satisfies
$M_0\otimes_A A_\infty=M[1/p]$. Thus $M_0$ is a
decompletion of $V$ on the Kummer tower. The action of
$\sigma$ on $M_0$ is $A$-linear, with matrix
$P_0\in1+p^\beta M_h(A^+)$, where $h=\rk\TT$.
Let $\sigma^\vee\in\Zp(-1)$ be dual to $\sigma$.
By \cite[Proposition 3.1.2 and proof of Proposition 3.2.3]{RC},
the geometric Sen operator is obtained by extending
\[
 \begin{aligned}
 M_0&\longrightarrow M_0\otimes_A\Omega^1_{A/C}(-1),\\
 m&\longmapsto (\log P_0)m\otimes d\log t\otimes\sigma^\vee
 \end{aligned}
\]
$\Ohat$-linearly. The $j$th term of the logarithm has
valuation at least $j\beta-v_p(j)\geq\beta$, since
$\beta>1/(p-1)$. This proves that 
$$ \Sen_\TT(V^+)\subset p^\beta V^+\otimes_{\cO_C}\cO_C\,dz(-1). $$
The proposition now follows by intersecting the right hand side of this inclusion 
over all $\beta < n,$ and noting that 
$\bigcap_{\delta>0}p^{-\delta}\Ohat^+=\Ohat^+.$ 
\end{proof}

\begin{lemma}\label{lem:Sen-base-change}
For a finite free $\Zp$-local system on $B,$ the geometric Sen
operator commutes with extension of complete algebraically
closed constant fields, and with pullback along a morphism
of smooth rigid spaces over a field.
\end{lemma}
\begin{proof}
Pullback over a fixed field is \cite[Theorem 1.0.3(5)]{RC}.
For an extension $C'/C$, work locally on a toric chart of $B.$ 
The construction in \cite[Proposition 3.2.3]{RC} computes the
operator by differentiating the action of an open subgroup of
the Kummer Galois group on a finite projective module at a
finite level of the tower. Scalar extension to the infinite
tower recovers $V$ from this module. Completed scalar extension
from $C$ to $C'$ preserves this description: the action
matrices, their convergent logarithms, Kummer differentials,
and Tate twists all commute with it. This proves the assertion.
\end{proof}

\subsection{The Hodge--Tate filtration}\label{sec:lattice}
\label{sec:compatibility}

We compare the lattices supplied by the local system and the
Hodge bundles. The comparison will be applied to the family on
the formal disc constructed in \S\ref{sec:compression}.

Let $K/\Qp$ be finite, and let $f_K:X_K\to B_K$ be the
analytification of a smooth projective morphism of smooth
$K$-varieties. Fix $m\geq0$, and put
\[
 \TT_K=(R^m(f_K)_{\et*}\Zp)/\mathrm{tors},\qquad
 E_K^i=R^{m-i}(f_K)_*\Omega^i_{X_K/B_K}.
\]
The relative de Rham comparison \cite[Theorem 8.8 and Remark 8.9]{Scholze}
identifies the filtered bundle with connection associated to
$\TT_K[1/p]$ with $R^m(f_K)_*\Omega^\bullet_{X_K/B_K}$.
Write $\theta_i:E_K^i\to E_K^{i-1}\otimes\Omega^1_{B_K/K}$
for its Higgs field.

Fix an embedding of $K$ into $C,$ and let
$g:B\to(B_K)_C$ be a morphism of smooth rigid spaces over $C$.
Write $g_K:B\to B_K$ for its composite with $(B_K)_C\to B_K$,
and put
\[
 \TT=g_K^*\TT_K,\quad E_B^i=g_K^*E_K^i,\quad
 V^+=\TT\otimes_{\Zp}\Ohat_B^+,\quad V=V^+[1/p].
\]
We also write
$\theta_i$ for the pullback Higgs field on $E_B^i$, with values in
$E_B^{i-1}\otimes\Omega^1_{B/C}$.

Let $\mathscr C_B$ be the pullback of
$\gr^0\cO\mathbb B_{\dR,B_K}$ to $B_{\proet}$ along $g_K$,
with coefficients in $\Ohat_B$. Taking the degree-zero graded
part of the relative de Rham comparison and pulling back gives
\begin{equation}\label{eq:graded-de-rham-comparison}
 \iota:V\otimes_{\Ohat_B}\mathscr C_B
 \xrightarrow{\ \sim\ }
 \bigoplus_{j=0}^m E_B^j\otimes_{\cO_B}\mathscr C_B(-j).
\end{equation}
Define $F_iV$ to be the inverse image of the sum over $j\leq i$
under $v\mapsto\iota(v\otimes1)$. This is the Hodge--Tate
filtration
\begin{equation}\label{eq:rational-filtration}
 0=F_{-1}V\subset F_0V\subset\cdots\subset F_mV=V.
\end{equation}
Thus $F_i=\Fil_{\HT}^{-i}$ in decreasing notation.
By \cite[proof of Lemma 3.2.1]{Howe}, the graded maps of
$\iota^{-1}$ are the scalar extensions to $\mathscr C_B$ of
isomorphisms
\[
 \kappa_i:E_B^i\otimes\Ohat_B(-i)
       \xrightarrow{\ \sim\ }\gr_i^F V.
\]

\begin{lemma}[Howe]\label{lem:Howe}
The geometric Sen operator satisfies
\[
 \Sen_\TT(F_iV)\subset
 F_{i-1}V\otimes\Omega^1_{B/C}(-1).
\]
Under $\kappa_i$ and $\kappa_{i-1}$, its induced graded map is
$\theta_i$.
\end{lemma}
\begin{proof}
Over $B_K$ this is \cite[Lemma 3.2.1]{Howe}.
For $B$ the assertion follows by pulling back along $g_K$, using
Lemma~\ref{lem:Sen-base-change}.
\end{proof}

\subsection{The integral bound}
Put $X=X_K\times_{B_K}B$, and suppose that $f:X\to B$ is the
rigid generic fibre of a smooth proper morphism $f:\fX\to\fB$ of smooth
$p$-adic formal schemes locally of finite type over $\cO_C$.
Assume that all $R^af_*\Omega^b_{\fX/\fB}$ are locally free
and commute with base change, and that $R^mf_{\et*}\Zp$ is
torsion-free. It then identifies with $\TT$. Put
\[
 E^i=R^{m-i}f_*\Omega^i_{\fX/\fB},\qquad
 E_i^+=E^i\otimes\Ohat_B^+(-i),\qquad
 \lambda=\zeta_p-1.
\]
Here differentials on formal schemes are continuous, and
$E^i\otimes\Ohat_B^+$ denotes pullback along the specialization
map $B_{\proet}\to\fB_{\et}$. The generic fibre of $E^i$ is
$E_B^i$. We regard $E_i^+$ as a submodule of $\gr_i^F V$ via
$\kappa_i$.

\begin{proposition}\label{prop:lattice}
In the almost category there is an $\Ohat_B^+$-submodule
$\cH\subset V^+$ such that
\begin{equation}\label{eq:lattice-bound}
 \lambda^mV^+\subset\cH\subset V^+,\qquad
 \gr_i^F\cH=\lambda^iE_i^+
 \qquad(0\leq i\leq m).
\end{equation}
Here $F_i\cH=\cH\cap F_iV$, and the equality of graded
pieces is taken inside $\gr_i^F V$.
\end{proposition}
\begin{proof}
We work in the almost category. To take relative pro-\'etale
cohomology before proper pushforward, use the relative topos
of \cite[\S2.1 and Proposition 5.7]{GK}, with its maps
\[
 X_{\proet}\xrightarrow{\nu_f}
 \mathscr D=B_{\proet}\times_{\fB_{\et}}\fX_{\et}
 \xrightarrow{\pi}B_{\proet},\qquad
 q:\mathscr D\longrightarrow\fX_{\et}.
\]
Here $\pi\circ\nu_f=f_{\proet}$ and $q$ is the other projection.
We equip $\mathscr D$ with the sheaf of rings 
$\Ohat_{\mathscr D}^+=\nu_{f*}\Ohat_X^+$, and take pullbacks
to $\mathscr D$ with coefficients in this ring. Put
\[
 K^+=R\nu_{f*}\Ohat_X^+,\qquad
 \widetilde K^+=L\eta_\lambda K^+,\qquad
 \Omega_{\mathscr D}^j=q^*\Omega^j_{\fX/\fB}.
\]
The d\'ecalage functor $L\eta_\lambda$ is represented, on a
nonnegative complex $P^\bullet$ of $\lambda$-torsion-free modules, by
\[
 (\eta_\lambda P)^j=
 \{x\in\lambda^jP^j:dx\in\lambda^{j+1}P^{j+1}\}.
\]
Since $H^0(K^+)=\nu_{f*}\Ohat_X^+$ is $\lambda$-torsion-free,
there is a natural map $\beta:\widetilde K^+\to K^+$
\cite[Lemma 6.10]{BMS}. Put $\cH=H^m(R\pi_*\widetilde K^+)$,
and let $\cH_i$ be the image of
$H^m(R\pi_*\tau_{\leq i}\widetilde K^+)$ in $\cH$.
The relative primitive comparison isomorphism 
\cite[Theorem 1.3 and proof of Theorem 8.8(i)]{Scholze}
identifies $H^m(R\pi_*K^+)$ with $V^+$. Thus $\beta$ induces
$b:\cH\to V^+$, which is an isomorphism after inverting $p$.
We will identify the graded pieces of $\cH$ and bound its
image under $b$ above and below. 

The relative integral Hodge--Tate comparison
\cite[Theorem 5.19]{GK} gives
\begin{equation}\label{eq:local-integral-comparison}
 H^j(\widetilde K^+)\simeq
 \lambda^j\Omega_{\mathscr D}^j(-j).
\end{equation}
Now take a formally \'etale 
$\fB$-morphism $\mathfrak U\to\widehat{\mathbb G}_{m,\fB}^{\,r}$,
where $\mathfrak U$ is an open of $\fX$, and let $u$ be the
pullback of one of the toric coordinates. Let $c(u)$ be the image
in $(R^1\nu_{f*}\Ohat_X^+)(1)$ of the Kummer class of $u$ on
the generic fibre of $\mathfrak U$.
Using \eqref{eq:local-integral-comparison}, one has 
\[
 H^1(\beta)(1)(\lambda\,d\log u)=\lambda\,c(u)
\]
\cite[Definition 8.2]{BMS}, \cite[(5.34)]{GK}. Taking exterior products 
then determines the map on cohomology induced by $\beta$ in every degree.
By \eqref{eq:local-integral-comparison} and coherent base change
\cite[Corollary 5.27]{GK}, canonical truncation of
$\widetilde K^+$ gives the spectral sequence
\begin{equation}\label{eq:integral-spectral-sequence}
 E_2^{a,j}=\lambda^j R^af_*\Omega^j_{\fX/\fB}\otimes\Ohat_B^+(-j)
 \ \Longrightarrow\ H^{a+j}(R\pi_*\widetilde K^+).
\end{equation}

We next compare the filtration on $\cH[1/p]$ with $F$.
Let $\mathscr C_X$ be the pullback of
$\gr^0\cO\mathbb B_{\dR,X_K}$ along $X\to X_K$,
with coefficients in $\Ohat_X$. The graded relative Poincar\'e resolution
\cite[Proposition 8.5]{Scholze} gives a quasi-isomorphism
\begin{equation}\label{eq:f*CBres}
 f_{\proet}^*\mathscr C_B\xrightarrow{\ \sim\ }
 \bigl(\mathscr C_X\xrightarrow{\bar\nabla_{X/B}}
 \mathscr C_X\otimes\Omega^1_{X/B}(-1)\longrightarrow\cdots\bigr).
\end{equation}
Here $\bar\nabla_{X/B}$ is the $\Ohat_X$-linear Higgs field induced from the connection 
on $\cO\mathbb B_{\dR,X_K}$ by taking the associated graded. 
The pullback on the left has coefficients in $\Ohat_X$.
The proof of \cite[Lemma 8.7(iv)]{Scholze} shows that 
each term 
$\mathscr C_X\otimes\Omega^j_{X/B}(-j)$ is $\nu_{f*}$-acyclic,
with direct image
$\Omega_{\mathscr D}^j[1/p]\otimes\pi^*\mathscr C_B(-j)$. 
The complex obtained from \ref{eq:f*CBres} by applying $\nu_{f*}$ 
has zero differentials: the coefficients in $\Ohat_{\mathscr D}^+[1/p]$ 
and the pulled-back algebra
$\pi^*\mathscr C_B$ are killed by $\bar\nabla_{X/B}$. 
Applying $R\nu_{f*}$ to the resolution therefore gives
\begin{equation}\label{eq:relative-splitting}
 K^+[1/p]\otimes\pi^*\mathscr C_B
 \simeq\bigoplus_{j\geq0}
 \Omega_{\mathscr D}^j[1/p]\otimes\pi^*\mathscr C_B(-j)[-j],
\end{equation}
where tensors are over $\Ohat_{\mathscr D}^+[1/p]$.
The algebra $\mathscr C_B$ is locally polynomial over
$\Ohat_B$, hence faithfully flat. Thus canonical truncation
through degree $i$ on the left of \eqref{eq:relative-splitting}
corresponds to the sum with $j\leq i$ on the right.

Applying $R\pi_*$ to \eqref{eq:relative-splitting} and taking
$H^m$ gives \eqref{eq:graded-de-rham-comparison}. Indeed,
coherent base change identifies the summands on the right,
and the relative de Rham comparison is constructed from the
same Poincar\'e resolution
\cite[proof of Theorem 8.8(ii)]{Scholze}.
The definition of $F$ and faithful flatness of $\mathscr C_B$
now give $b(\cH_i[1/p])=F_iV.$ 

The cohomology maps in \eqref{eq:relative-splitting} 
are compatible with  \eqref{eq:local-integral-comparison} via 
the map $\beta.$ Indeed, after twisting by $(1)$, the inverse degree-one map sends
$d\log u$ to $c(u)\otimes1$, up to sign
\cite[Lemma 6.17]{Scholze}. This agrees with $H^1(\beta)(1)$
on $\lambda\Omega_{\mathscr D}^1$ after scalar extension to
$\pi^*\mathscr C_B$. Exterior products give agreement in every
degree. In particular $b[1/p]$ induces the maps $\kappa_i,$ up to signs,
on associated gradeds.  
Now \eqref{eq:relative-splitting} implies rational degeneration of
\eqref{eq:integral-spectral-sequence} which then implies integral
degeneration, since the $E_2$ terms are $p$-torsion-free.
Thus $\cH$ and $\cH/\cH_i$ are $p$-torsion-free. As $b[1/p]$ is an
isomorphism, $b$ embeds $\cH$ in $V^+$; the equality
$b(\cH_i[1/p])=F_iV$ then gives $\cH_i=\cH\cap F_iV$.
Under this identification, the preceding comparison gives
\[
 \gr_i^F\cH=\lambda^iE_i^+\subset\gr_i^F V.
\]

Finally, by \cite[Lemma 6.9]{BMS}, multiplication by $\lambda^m$ on
$\tau_{\leq m}K^+$ factors through
$\tau_{\leq m}\widetilde K^+$. Apply $R\pi_*$ and take $H^m$;
truncation above $m$ does not affect this cohomology. It follows
that $\lambda^mV^+\subset\cH$.
\end{proof}

\subsection{The estimate on a disc}
Keep the hypotheses of Theorem~\ref{thm:good-model}, and let
$C'/C$ be a complete algebraically closed extension. Put
$\mathfrak D=\Spf\cO_{C'}\langle z\rangle$, and write
$\mathbb D$ for its rigid generic fibre. For an $\cO_K$-morphism
$\gamma:\mathfrak D\to\widehat{\bB}$, let
$\gamma_\eta:\mathbb D\to\bB_K^{\mathrm{an}}$ be its generic
fibre. The pullback family
$f_\gamma:\widehat{\bX}\times_{\widehat{\bB}}\mathfrak D
\to\mathfrak D$ has Hodge bundles $E_\gamma^i=\gamma^*E^i$
and local system $\TT_\gamma=\gamma_\eta^*\TT$.
Write
\[
 \theta_{\gamma,i}:E_\gamma^i\longrightarrow
 E_\gamma^{i-1}\otimes\Omega^1_{\mathfrak D/\cO_{C'}}
\]
for its Higgs field, and put $\theta_\gamma=\bigoplus_i\theta_{\gamma,i}$.

\begin{proposition}\label{prop:local-estimate}
If $\TT_\gamma/p^n$ is constant on $\mathbb D$ and $n>\eps$, then
\[
 v\bigl(\theta_\gamma(\partial_z)|_0\bigr)
 \geq n-(m+1)\eps.
\]
\end{proposition}
\begin{proof}
Put $V_\gamma^+=\TT_\gamma\otimes\Ohat_{\mathbb D}^+$.
By Proposition~\ref{prop:Sen-small}, the contraction
$S=\Sen_{\TT_\gamma}(\partial_z)$ sends $V_\gamma^+$ into
$p^nV_\gamma^+(-1)$. Let $\cH_\gamma\subset V_\gamma^+$ denote
the lattice $\cH$ of Proposition~\ref{prop:lattice}, applied
to the pullback family $f_\gamma$ over $\cO_{C'}$. Then
\[
 p^{-n}\lambda^m S(\cH_\gamma)
 \subset\lambda^mV_\gamma^+(-1)\subset\cH_\gamma(-1).
\]
By Lemma~\ref{lem:Howe}, this operator lowers the filtration
on $\cH_\gamma$. The factors $\lambda^i$ and $\lambda^{i-1}$
in the source and target graded pieces give, after cancelling
the Tate twists, an almost integral map
\[
 p^{-n}\lambda^{m+1}\theta_{\gamma,i}(\partial_z):
 E_\gamma^i\otimes\Ohat_{\mathbb D}^+
 \longrightarrow E_\gamma^{i-1}\otimes\Ohat_{\mathbb D}^+
 \qquad(1\leq i\leq m).
\]
Evaluation at $z=0$ gives the asserted bound, since
$v(\lambda)=\eps$. Almost inclusions suffice for this valuation
inequality, as observed in \S\ref{sec:small-Sen}.
\end{proof}

\section{Compressions and bounded derivations}
\label{sec:compression}

We recall the field-theoretic definition of essential dimension at $p$.
For a finite \'etale $F$-scheme $Y$, where $F/C$ is a finitely
generated field, define $\ed_{C,p}(Y)$ to be the least
$\trdeg_C L$ for which there exist a finite extension $F'/F$
of degree prime to $p$, a finitely generated subfield
$C\subset L\subset F'$, and a finite \'etale $L$-scheme $Y_L$
such that $Y_{F'}\simeq(Y_L)_{F'}$.
For a finite local system on an integral variety, we apply this
definition to its \'etale space at the generic point.

\subsection{Valuations and bounded derivations}\label{sec:valued-field}
Let $C$ be a complete algebraically closed extension of $\Qp$,
and let $F/C$ be a finitely generated extension of transcendence
degree $b$. Equip $F$ with a valuation $v$ extending that of $C$,
normalized by $v(p)=1$, with
$v(F^\times)=v(C^\times)=\mathbb Q$. Write $\widehat F$ for its
completion. Choose a basis $\partial_1,\ldots,\partial_b$ of
$\Der_C(F)$ such that
\[
 v(\partial_j(a))\geq v(a)\qquad(a\in F).
\]
These derivations extend continuously to $\widehat F$ and preserve
$\cO_{\widehat F}$. Put
\[
 \mathcal D^+=\bigoplus_{j=1}^b\cO_{\widehat F}\partial_j,
 \qquad \mathcal D=\mathcal D^+[1/p].
\]
For a finite extension $F'/F$, write $\widehat F'$ for its
completion at a chosen extension of the valuation.

\begin{lemma}\label{lem:unramified}
If $\widehat F'/\widehat F$ is finite of degree prime to $p$, then
$\cO_{\widehat F'}/\cO_{\widehat F}$ is finite \'etale. Each $\partial_j$
extends uniquely to a derivation of $\widehat F'$ preserving
$\cO_{\widehat F'}$.
\end{lemma}
\begin{proof}
The value group of $\widehat F$ is divisible, so the ramification
index is one. By Ostrowski's lemma
\cite[Chapter 11, Lemma 11.17]{Kuhlmann}, the defect is a
power of $p$, as is the inseparable residue degree.
Since $[\widehat F':\widehat F]$ is prime to $p$, the residue extension is
separable of degree $[\widehat F':\widehat F]$.

By \cite[Tag 04GK]{Stacks}, the residue extension lifts to
a finite \'etale $\cO_{\widehat F}$-algebra $\cO'$. Henselian lifting embeds
$\cO'$ in $\cO_{\widehat F'}$, and equality of degrees gives $\Frac \cO'=\widehat F'$.
Since $\cO'$ is normal, $\cO'=\cO_{\widehat F'}$.
The assertion about derivations follows from
formal \'etaleness; see \cite[Tag 00UP]{Stacks}.
\end{proof}

For a finite free $\cO_{\widehat F}$-module $\Lambda$, let
$v_\Lambda$ denote the minimum of the coordinate valuations in
any $\cO_{\widehat F}$-basis. We use this notation on
$\Lambda[1/p]$ and after any valued extension of $\widehat F$.
Let $\theta:\mathcal D^+\to\Lambda$ be an $\cO_{\widehat F}$-linear
map whose reduction has rank $d_0$. Fix $F'/F$ and an extension of the
valuation for which $[\widehat F':\widehat F]$ is prime to $p$.

\begin{lemma}\label{lem:annihilator}
Let $C\subset L\subset \widehat F'$ be a finitely generated field
with $\trdeg_C L=r<d_0$. There is
$D\in\mathcal D^+\otimes_{\cO_{\widehat F}}\cO_{\widehat F'}$
such that $D|_L=0$ and $v_\Lambda(\theta(D))=0$.
\end{lemma}
\begin{proof}
Extend scalars to $\cO_{\widehat F'}$, retaining the notation
$\mathcal D$, $\mathcal D^+$, $\Lambda$, and $\theta$.
Choose a transcendence basis $x_1,\ldots,x_r$ of $L/C$.
The equations $D(x_j)=0$ impose at most $r$ linear
conditions on $\mathcal D$. In characteristic zero they
also imply $D|_L=0$. Their solution space $W$ has
dimension at least $b-r$.

The quotient $\mathcal D^+/(W\cap\mathcal D^+)$ is finite
and torsion-free over the valuation ring $\cO_{\widehat F'}$, hence
free by \cite[Tags 0539 and 00NZ]{Stacks}. Thus
$W\cap\mathcal D^+$ is a direct summand of $\mathcal D^+$
of rank $\dim W$.

The reduction of $W\cap\mathcal D^+$ has dimension at least
$b-r>b-d_0$. It cannot be contained in the kernel of the
reduction of $\theta$, which has dimension $b-d_0$. Choose a
vector in this reduction outside the kernel, and lift it to
$D\in W\cap\mathcal D^+$. This derivation has the required
properties.
\end{proof}

\subsection{The exponential disc}

\begin{lemma}\label{lem:flow}
Let $D$ be a $C$-linear derivation of $\widehat F'$ preserving
$\cO_{\widehat F'}$, and let $c\in C$ satisfy $v(c)>\eps$.
For an indeterminate $z$, the map
\[
 a\longmapsto\exp(czD)(a)
   =\sum_{j\geq0}\frac{c^jD^j(a)}{j!}z^j
\]
is a $C$-algebra embedding $\widehat F'\hookrightarrow \widehat F'\langle z\rangle$.
It maps $\cO_{\widehat F'}$ into $\cO_{\widehat F'}\langle z\rangle$,
and it fixes every element annihilated by $D$.
\end{lemma}
\begin{proof}
Since $v(\widehat F'^\times)=v(C^\times)$, dividing $a\ne0$ by a
constant of the same valuation shows that
$v(D(a))\geq v(a)$. This also holds for $D^j$. Hence
\begin{equation}\label{eq:flow-bound}
 v\left(\frac{c^jD^j(a)}{j!a}\right)
 \geq j\bigl(v(c)-\eps\bigr),
\end{equation}
using $v_p(j!)\leq j/(p-1)$. The series converges in
$\widehat F'\langle z\rangle$, and the Leibniz rule shows that
$\exp(czD)$ is a $C$-algebra homomorphism. Evaluation at
$z=0$ is a left inverse to $\exp(czD)$, so $\exp(czD)$
is injective.
By \eqref{eq:flow-bound}, $\exp(czD)$ maps $\cO_{\widehat F'}$ into
$\cO_{\widehat F'}\langle z\rangle$. If $D(a)=0$, all positive-degree
terms in the defining series vanish, so $\exp(czD)(a)=a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:good-model}]
After replacing $\bB$ by an affine open meeting the generic
point of its special fibre, write $\bB=\Spec A$ and choose
\'etale coordinates $t_1,\ldots,t_b$ over $\cO_K$, where
$b=\dim\bB_K$. We may also trivialize the Hodge bundles and
arrange that the reduction of \eqref{eq:contraction} has rank
$d_0$ throughout this open.

Take $F=\kappa(\bB_C)$ with the Gauss valuation defined by the
generic point $\eta$ of $\bB_{\overline k}$. It extends the
valuation of $C$, has value group $\mathbb Q$, and has residue
field $\kappa(\bB_{\overline k})$.
The coordinate derivations $\partial_j=\partial/\partial t_j$
preserve $A\otimes_{\cO_K}\cO_C$ and its localization at $\eta$.
For $a\in F$, normalizing its numerator and denominator by
constants of $C$ and applying the quotient rule gives
$v(\partial_j(a))\geq v(a)$. The reductions of the $\partial_j$
form a basis of $T_{\bB_{\overline k}/\overline k,\eta}$.
Put
\[
 \Lambda=\bigoplus_i\Hom_{\cO_{\widehat F}}
 (E^i\otimes_A\cO_{\widehat F},E^{i-1}\otimes_A\cO_{\widehat F}).
\]
The Higgs contraction induces $\theta:\mathcal D^+\to\Lambda$
whose reduction has rank $d_0$.

Suppose that $\TT/p$ admits a compression of dimension
$r<d_0$. Thus there is an extension
$F'/F$ of degree prime to $p$ and a subfield
$C\subset L\subset F'$, of transcendence degree $r$,
over which the finite \'etale space of $\TT/p$ descends
to a finite \'etale $L$-scheme $Y_L$.
The algebra $F'\otimes_F\widehat F$ is a product of
finite extensions of $\widehat F$. Since the sum of their degrees
is prime to $p$, at least one factor has degree prime to $p$.
Choose the corresponding valuation on $F'$; its completion
$\widehat F'$ is this factor.

Choose the bounded derivation $D$ of
Lemma~\ref{lem:annihilator}. Since $p>m+3$, we may choose
$c\in C$ with
\[
 \eps<v(c)<1-(m+1)\eps.
\]
Let $C'$ be a completed algebraic closure of $\widehat F'$ and
put
$\gamma^*=\exp(czD):\widehat F'\to\widehat F'\langle z\rangle$.
The restriction $\gamma^*|_A$ takes values in
$\cO_{C'}\langle z\rangle$, and hence gives a
formal map
\[
 \gamma:\Spf\cO_{C'}\langle z\rangle\longrightarrow
 \widehat{\bB}_{\cO_{C'}}.
\]
Here $\widehat{\bB}_{\cO_{C'}}$ is the $p$-adic completion
of $\bB\times_{\cO_K}\cO_{C'}$, and $(d\gamma)|_0(\partial_z)=cD$.
Write $\gamma_\eta:\mathbb D\to\bB_{C'}$ for the generic fibre,
where $\mathbb D=\Spa(C'\langle z\rangle,\cO_{C'}\langle z\rangle)$.

By the definition of the compression, the \'etale space of
$\gamma_\eta^*(\TT/p)$ is identified with $Y_L\times_L\mathbb D$.
Since $D|_L=0$, the map $\gamma^*|_L:L\to C'\langle z\rangle$
factors through the algebraically closed field $C'$, so this
\'etale space is constant. Its module operations are constant
as well, since $\mathbb D$ is connected.

Proposition~\ref{prop:local-estimate} now gives
\[
 v\bigl(\theta_\gamma(\partial_z)|_0\bigr)
 \geq 1-(m+1)\eps.
\]
But this matrix is $c\theta(D)$ and $\theta(D)$ has a
unit entry. Its valuation is $v(c)<1-(m+1)\eps$, a
contradiction.
\end{proof}

\subsection{The estimate for an arbitrary prime}\label{sec:fixed-prime}

We now remove the restriction on $p$ and the hypothesis of good
reduction by passing to sufficiently high $p$-power levels.
The rational Hodge--Tate comparison at a fixed analytic point
gives a valuation estimate with a constant independent of the
level and the compression; increasing the exponent absorbs
this constant.

Let $K/\Qp$ be finite, put $C=\widehat{\overline K}$, and let
$f:X\to B$ be smooth projective, with $B/K$ smooth and geometrically
integral. Put
\[
 \TT=(R^m f_{\et*}\Zp)/\mathrm{tors},\qquad
 E_K^i=R^{m-i}f_*\Omega^i_{X/B}.
\]
The Gauss--Manin connection on $R^mf_*\Omega^\bullet_{X/B}$
induces a Higgs contraction
\[
 \theta:T_{B/K}\longrightarrow\bigoplus_i\Hom(E_K^i,E_K^{i-1}).
\]
Let $d$ be its generic rank.

\begin{theorem}\label{thm:fixed-prime}
There is an integer $n_0\geq1$ such that
\[
 \ed_{C,p}(\TT/p^n|_{B_C})\geq d\qquad(n\geq n_0).
\]
\end{theorem}
\begin{proof}
We may assume $d>0$. After a finite extension of $K$, choose
a closed analytic polydisc $U_K\subset B^{\mathrm{an}}$ in the
rank-$d$ locus of $\theta$, with coordinates $t_1,\ldots,t_b$
obtained by rescaling algebraic \'etale coordinates, where
$b=\dim B$. Put $U=(U_K)_C$ and
$A=C\langle t_1,\ldots,t_b\rangle$. Specialize \S\ref{sec:valued-field}
to $F=\kappa(B_C)$ with the Gauss valuation induced by $A$ and
$\partial_j=\partial/\partial t_j$.
Since the subfield $C(t_1,\ldots,t_b)\subset F$ is dense in $\Frac A$,
the inclusion $A\hookrightarrow\widehat F$ defines the Gauss point
$\eta:\Spa(\widehat F,\cO_{\widehat F})\to U$.

Fix a completed algebraic closure $C'$ of $\widehat F$, and
write $\bar\eta\in U_{C'}(C')$ for the extension of $\eta$ to $C'$.
Put $(E_K^i)_{\widehat F}=\eta^*E_K^i$. The Higgs contraction at $\eta$ is
\[
 \theta:\mathcal D\longrightarrow
 G_{\widehat F}:=\bigoplus_i\Hom_{\widehat F}((E_K^i)_{\widehat F},(E_K^{i-1})_{\widehat F}).
\]
The image $\theta(\mathcal D^+)$ is a finitely generated torsion-free
module over the valuation ring $\cO_{\widehat F}$, hence free of rank $d$
by \cite[Tags 0539 and 00NZ]{Stacks}.
To preserve this rank on reduction, extend an $\cO_{\widehat F}$-basis
of $\theta(\mathcal D^+)$ to an $\widehat F$-basis of $G_{\widehat F}$, and let
$\Lambda\subset G_{\widehat F}$ be its $\cO_{\widehat F}$-span. Then
$\theta(\mathcal D^+)$ is a direct summand of $\Lambda$;
in particular, the reduction of $\theta:\mathcal D^+\to\Lambda$
has rank $d$.

We now replace Proposition~\ref{prop:local-estimate}
by an estimate with a constant depending on $\bar\eta$ and
$\Lambda$. Put
\[
 V=\TT_{\bar\eta}\otimes_{\Zp}C',\qquad
 V^+=\TT_{\bar\eta}\otimes_{\Zp}\cO_{C'}.
\]
Pulling \eqref{eq:rational-filtration} back to $\bar\eta$
gives a filtration $F$ on $V$. The comparison maps $\kappa_i$
of \S\ref{sec:lattice} identify $\gr_i^F V$ with
$(E_K^i)_{\bar\eta}(-i)$.
Let $M\subset\Hom_{C'}(V,V(-1))$ consist of the maps $u$ with
$u(F_iV)\subset F_{i-1}V(-1)$ for every $i$.
Using these identifications, taking associated graded and
cancelling the Tate twists defines
\[
 \rho:M\longrightarrow G_{\widehat F}\otimes_{\widehat F} C',\qquad
 u\longmapsto(\gr_i u)_i.
\]
Since $\rho$ extends to a $C'$-linear map on
$\Hom_{C'}(V,V(-1))$, there is an integer $a\geq0$ such that
\[
 p^a\rho\bigl(M\cap\Hom_{\cO_{C'}}(V^+,V^+(-1))\bigr)
 \subset\Lambda\otimes_{\cO_{\widehat F}}\cO_{C'}.
\]

Put $\mathbb D=\Spa(C'\langle z\rangle,\cO_{C'}\langle z\rangle)$.
For a map $\gamma:\mathbb D\to U_{C'}$ with $\gamma(0)=\bar\eta$,
write $\theta_\gamma=\gamma^*\theta\circ d\gamma$.
Lemmas~\ref{lem:Howe} and~\ref{lem:Sen-base-change} give
\[
 \rho\bigl(\Sen_{\gamma^*\TT}(\partial_z)|_0\bigr)
   =\theta_\gamma(\partial_z)|_0.
\]
Proposition~\ref{prop:Sen-small} therefore gives
\begin{equation}\label{eq:point-bound}
 v_\Lambda\bigl(\theta_\gamma(\partial_z)|_0\bigr)\geq n-a
\end{equation}
whenever $\gamma^*(\TT/p^n)$ is constant and $n>\eps$.
The constant $a$ is independent of $\gamma$ and of the compression.

Now a compression of dimension $r<d$ gives a finite extension
$F'/F$ of degree prime to $p$ and a subfield
$C\subset L\subset F'$ with $\trdeg_C L=r$.
As in the proof of Theorem~\ref{thm:good-model}, choose a
completion $\widehat F'$ with $[\widehat F':\widehat F]$ prime to $p$,
and embed $\widehat F'$ in the fixed $C'$. Lemma~\ref{lem:annihilator},
with $d_0=d$, gives
$D\in\mathcal D^+\otimes_{\cO_{\widehat F}}\cO_{\widehat F'}$ such that
$D|_L=0$ and $v_\Lambda(\theta(D))=0$.
For $n>a+\eps$, choose $c\in C$ with $\eps<v(c)<n-a$.
By Lemma~\ref{lem:flow}, the restriction of
$\gamma^*=\exp(czD)$ to $A$ defines $\gamma:\mathbb D\to U_{C'}$ with
$\gamma(0)=\bar\eta$ and $(d\gamma)|_0(\partial_z)=cD$.
Since $D|_L=0$, the argument in the proof of
Theorem~\ref{thm:good-model} shows that $\gamma^*(\TT/p^n)$
is constant. But
\eqref{eq:point-bound} would give
\[
 n-a\leq v_\Lambda\bigl(\theta_\gamma(\partial_z)|_0\bigr)
       =v(c)<n-a.
\]
This contradiction proves the assertion for any integer
$n_0>a+\eps$.
\end{proof}

\subsection{Spreading out}\label{sec:spreading}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The Higgs contraction \eqref{eq:contraction} has generic rank
$d=\dim\Phi(B)$. After spreading out in characteristic zero,
choose a specialization $f_E:X_E\to B_E$ over a number field
$E\subset\mathbb C$ whose Higgs contraction still has generic
rank $d$. By \cite[Theorem 10.2]{RS}, applied to the frame
torsors of $\HH/p^n$, and \cite[Lemma 2.2.4]{FKW21},
essential dimension at $p$ cannot increase under this
specialization. We may therefore replace $f$ by
$f_E\times_E\mathbb C$, retaining the notation $f$ and $\HH$.

For each prime $p$, choose a place $v\mid p$ of $E$ and put
$K=E_v$, $C=\widehat{\overline K}$, $f_K=f_E\times_E K$, and
$\TT=(R^m f_{K,\et*}\Zp)/\mathrm{tors}$.
By the \'etale--Betti comparison isomorphism and invariance of essential dimension
under extension of algebraically closed base fields
\cite[Lemma 2.2.5 and \S2.2.6]{FKW21},
\begin{equation}\label{eq:change-constants}
 \ed_p(\HH/p^n)=\ed_{C,p}(\TT/p^n),\qquad n\geq1.
\end{equation}

After shrinking $B_E$ and inverting an integer $M\geq1$,
spread out $f_E$ to a smooth projective morphism $\bX\to\bB$,
where $\bB$ is smooth over $\cO_E[1/M]$ with geometrically
integral fibres. We may arrange that the Hodge
and de Rham cohomology sheaves of $\bX/\bB$ and the Hodge filtration are
locally free and commute with base change
\cite[Tags 0FM0 and 0B8W]{Stacks}, and that the Higgs contraction
has rank $d$ on every fibre. Enlarge $M$ to exclude the primes dividing
the torsion in $R^m f_*\mathbb Z$. For $p\nmid M$, the base
change to $\cO_K$ then satisfies the hypotheses of
Theorem~\ref{thm:good-model}, with special-fibre Higgs rank $d$.
Together with \eqref{eq:change-constants}, this gives
\[
 \ed_p(\HH/p)\geq d\qquad(p>p_0)
\]
for some $p_0\geq2$. By \cite[Lemma 2.1.6]{FKW21},
$\ed_p(\HH/p^n)\geq\ed_p(\HH/p)$, so the same lower bound
holds for every $n\geq1$ when $p>p_0$.

For each prime $p\leq p_0$, Theorem~\ref{thm:fixed-prime}
and \eqref{eq:change-constants} give the same bound for
$n\geq n_0(p)$, for some integer $n_0(p)\geq1$. This proves 
the theorem.
\end{proof}

\end{document}